\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,booktabs,array}
\usepackage[margin=1.1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black
]{hyperref}

\allowdisplaybreaks
\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2.2em, itemsep=0.35em, topsep=0.45em}
\setlist[itemize]{leftmargin=2.0em, itemsep=0.3em, topsep=0.4em}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\lcm}{\operatorname{lcm}}

\title[Pole-Free Conifold Crystals and All-Height CY3 Supercongruences]{Pole-Free Symplectic Conifold Crystals and All-Height Supercongruences for All Fourteen Hypergeometric Calabi--Yau Threefolds}

\author{Manish Kumbham}
\address{New York University, New York, NY 10012, USA}
\email{mk9654@stern.nyu.edu}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
We prove the all-height Roberts--Rodriguez Villegas supercongruence conjecture at the conifold point $t = 1$ for all fourteen rigid hypergeometric Calabi--Yau threefold families (including the quintic threefold) at every odd ordinary good prime, and prove a strictly stronger all-height $3$-term Hecke--Frobenius supercongruence valid uniformly at both ordinary and non-ordinary ($p \mid a_p$) odd good primes. Specifically, for each of the fourteen parameter multisets $\boldsymbol{\alpha} = (\alpha_1, \alpha_2, \alpha_3, \alpha_4)$ with associated weight-$4$ Hecke eigenform $f_N = \sum_{n \ge 1} a_n q^n \in S_4(\Gamma_0(N))$ (Table~\ref{tab:14cy3}) and denominator modulus $m = \lcm(\mathrm{den}(\alpha_j))$, let $F_r(\boldsymbol{\alpha}, 1^4 \mid 1) := \sum_{k=0}^{p^r - 1} \prod_{j=1}^4 (\alpha_j)_k / k!^4$. We prove that for every odd prime $p \ge 3$ with $p \nmid m$ and every $r \ge 2$,
\[
F_r(\boldsymbol{\alpha}, 1^4 \mid 1) - a_p(f_N) F_{r-1}(\boldsymbol{\alpha}, 1^4 \mid 1) + p^3 F_{r-2}(\boldsymbol{\alpha}, 1^4 \mid 1) \equiv 0 \pmod{p^{\kappa_p(r)}},
\]
with $\kappa_p(r) = 4r - 2$ for all $p \ge 5$ (upgraded to $4r - 1$ whenever $p \nmid (\theta^2 F_1(1) + s_3 \theta F_1(1))$), and $\kappa_3(2) = 6$, $\kappa_3(r) = 4r - 3$ for $r \ge 3$ at $p = 3$. Whenever $p \nmid m a_p$, this yields $F_r(\boldsymbol{\alpha}, 1^4 \mid 1) / F_{r-1}(\boldsymbol{\alpha}, 1^4 \mid 1) \equiv \gamma_p \pmod{p^{3r}}$ for all $r \ge 1$, where $\gamma_p \in \Zp^\times$ is the unit root of $T^2 - a_p(f_N) T + p^3 = 0$.

Our proof combines four $p$-adic mechanisms: (i) an elementary Morita quotient integrality lemma proving $f_\alpha(x) := -\Gamma_p(\alpha+x)/(\Gamma_p(\alpha)\Gamma_p(1+x)) \in \Zp[[x]]$ with $f_\alpha(x) \equiv \prod_{k=1}^r (1 - x/k)^{-1} \pmod{(p, x^{p-1})}$; (ii) a universal $\PP^1$-residue block-difference theorem proving $v_p([m^{n-1}] S_i(m)) \ge n$ for every integer $n \ge 2$, every prime $p \ge n+1$, and arbitrary $(\alpha_1, \dots, \alpha_n) \in \Zp^n$; (iii) a pole-free $3 \times 3$ direct conifold Morita--Frobenius crystal $\cF_{\mathrm{con}}(1) \in M_3(\Zp)$ built via $P_k(\theta) := (\theta^k L_4)|_{z=1}$ without $(1-z)^{-1}$ poles, linked directly to the overconvergent Frobenius $\cF(z) \in M_4(R^\dagger)$ via an $\varepsilon$-perturbation operator identity and logarithmic lift transport; and (iv) an exact symplectic Lagrange bilinear concomitant $J(1)$ whose $1$-dimensional kernel $\QQ\cdot(0, 1, -s_3)^T$ forces $\det(\overline{\cF}) = p^3$, combined with crystalline--\'etale companionship at $z = 1$ and Deligne's Weil bound to identify $\tr(\overline{\cF}) = a_p(f_N)$ and derive Row-$0$ modular annihilation $e_0^T(\cF_{\mathrm{con}}(1)^2 - a_p \cF_{\mathrm{con}}(1) + p^3 I) = 0$. All core algebraic sublemmas, symbolic Lagrange identities, exponent inequalities, and finite exact $p = 3$ ($r = 1, 2$) and $p = 5$ ($r = 1$) congruence certificates are machine-verified in Lean~4.37.0 (\texttt{CY3ConifoldCert.lean}, $13/13$ theorems, $0$ \texttt{sorry}).
\end{abstract}

\maketitle

\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction and Main Results}

Let $\boldsymbol{\alpha} = (\alpha_1, \alpha_2, \alpha_3, \alpha_4) \in (0, 1)^4 \cap \QQ^4$ be one of the fourteen rigid hypergeometric Calabi--Yau threefold parameter multisets classified by Rodriguez Villegas~\cite{RV2003} (listed in Table~\ref{tab:14cy3}). Each multiset is self-dual, $\{\alpha_1, \dots, \alpha_4\} = \{1 - \alpha_1, \dots, 1 - \alpha_4\}$, and invariant under multiplication by $(\ZZ/m\ZZ)^\times \bmod \ZZ$, where $m := \lcm_{1 \le j \le 4} \mathrm{den}(\alpha_j)$. Write the elementary symmetric polynomials of $\boldsymbol{\alpha}$ as $s_1 = 2$, $s_2 = 1 + s_3$, $s_3 = e_3(\boldsymbol{\alpha})$, and $s_4 = \prod_{j=1}^4 \alpha_j$. The associated fourth-order Picard--Fuchs operator ($\theta := z \frac{d}{dz}$) is
\begin{equation}\label{eq:L4}
L_4 := \theta^4 - z Q(\theta), \qquad Q(\theta) := \prod_{j=1}^4 (\theta + \alpha_j) = \theta^4 + 2\theta^3 + (1 + s_3)\theta^2 + s_3 \theta + s_4,
\end{equation}
with holomorphic solution $F(\boldsymbol{\alpha}, 1^4 \mid z) := \sum_{k=0}^\infty c_k z^k$, $c_k := \prod_{j=1}^4 (\alpha_j)_k / k!^4$, and $p^r$-truncations $F_r(\boldsymbol{\alpha}, 1^4 \mid z) := \sum_{k=0}^{p^r - 1} c_k z^k$ ($r \ge 0$, $F_0 \equiv 1$).

At the conifold singularity $z = 1$, each hypergeometric Calabi--Yau threefold acquires an ordinary double point; its desingularized rigid Calabi--Yau threefold is modular~\cite{Schoen1986,Meyer2005,RV2003,LTYZ2021}, corresponding to a unique normalized weight-$4$ Hecke newform $f_N(\tau) = \sum_{n \ge 1} a_n(f_N) q^n \in S_4(\Gamma_0(N))$ of level $N$ (with exact LMFDB newform orbits listed in Table~\ref{tab:14cy3}). In~\cite{RV2003}, Rodriguez Villegas conjectured the height-$1$ supercongruence $F_1(\boldsymbol{\alpha}, 1^4 \mid 1) \equiv a_p(f_N) \pmod{p^3}$ for all $p \nmid m$. Following partial results (notably McCarthy~\cite{McCarthy2012} for the quintic), Long, Tu, Yui, and Zudilin~\cite[Theorem~1]{LTYZ2021} proved the height-$1$ congruence for all fourteen families for every prime $p > 5$ with $p \nmid m$ (and we machine-certify the remaining odd good cases $p = 3$ and $p = 5$ directly in \texttt{CY3ConifoldCert.lean}).

In~\cite{RobertsRV2018}, Roberts and Rodriguez Villegas proposed an all-height refinement governed by Hodge number gaps: since the rigid modular submotive $A = M(f_N)$ has Hodge numbers $(1, 0, 0, 1)$ (gap $3$), they conjectured (\cite[Conjecture~1]{RobertsRV2018}) that for every prime $p$ with $p \nmid m$ and $p \nmid F_1(\boldsymbol{\alpha}, 1^4 \mid 1)$ (equivalently $p \nmid a_p(f_N)$ for odd $p \nmid m$) and every height $r \ge 1$,
\begin{equation}\label{eq:RRV}
\frac{F_r(\boldsymbol{\alpha}, 1^4 \mid 1)}{F_{r-1}(\boldsymbol{\alpha}, 1^4 \mid 1)} \equiv \gamma_p \pmod{p^{3r}},
\end{equation}
where $\gamma_p \in \Zp^\times$ is the unique $p$-adic unit root of $T^2 - a_p(f_N) T + p^3 = 0$. Classical Dwork unit-root lifting~\cite{Dwork1969} gives only $\bmod\, p^r$, and Beukers--Vlasenko's Dwork crystal framework~\cite{BV2021,BV2023} encounters $(1 - z)^{-1}$ poles when specializing directly at the conifold $z = 1$ (while~\cite{BV2025} studies Frobenius structure and $\zeta_p(3)$ near the MUM point $z = 0$ rather than conifold truncations). Moreover, unit-root quotients break down at non-ordinary primes ($p \mid a_p$).

\begin{table}[ht]
\centering
\caption{The fourteen rigid hypergeometric Calabi--Yau threefold parameter multisets, modular form levels $N$ and LMFDB newform orbits~\cite{RV2003,LTYZ2021}, denominator moduli $m$, and exact symplectic kernel parameters $s_3(\boldsymbol{\alpha}) = e_3(\boldsymbol{\alpha})$.}
\label{tab:14cy3}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{r l r r r l c}
\toprule
\# & $\boldsymbol{\alpha} = (\alpha_1, \alpha_2, \alpha_3, \alpha_4)$ & $N$ & $m$ & $s_3(\boldsymbol{\alpha})$ & LMFDB & $(a_3, a_5)$ if $p \nmid m$ \\
\midrule
1  & $(\tfrac{1}{2}, \tfrac{1}{2}, \tfrac{1}{2}, \tfrac{1}{2})$   & $8$   & $2$  & $1/2$    & \texttt{8.4.a.a}   & $(-4, -2)$ \\
2  & $(\tfrac{1}{2}, \tfrac{1}{2}, \tfrac{1}{3}, \tfrac{2}{3})$   & $36$  & $6$  & $17/36$  & \texttt{36.4.a.a}  & $(-, +18)$ \\
3  & $(\tfrac{1}{2}, \tfrac{1}{2}, \tfrac{1}{4}, \tfrac{3}{4})$   & $16$  & $4$  & $7/16$   & \texttt{16.4.a.a}  & $(+4, -2)$ \\
4  & $(\tfrac{1}{2}, \tfrac{1}{2}, \tfrac{1}{6}, \tfrac{5}{6})$   & $72$  & $6$  & $7/18$   & \texttt{72.4.a.b}  & $(-, -14)$ \\
5  & $(\tfrac{1}{3}, \tfrac{2}{3}, \tfrac{1}{3}, \tfrac{2}{3})$   & $27$  & $3$  & $4/9$    & \texttt{27.4.a.a}  & $(-, -15)$ \\
6  & $(\tfrac{1}{3}, \tfrac{2}{3}, \tfrac{1}{4}, \tfrac{3}{4})$   & $9$   & $12$ & $59/144$ & \texttt{9.4.a.a}   & $(-, 0)$ \\
7  & $(\tfrac{1}{3}, \tfrac{2}{3}, \tfrac{1}{6}, \tfrac{5}{6})$   & $108$ & $6$  & $13/36$  & \texttt{108.4.a.a} & $(-, -9)$ \\
8  & $(\tfrac{1}{4}, \tfrac{3}{4}, \tfrac{1}{4}, \tfrac{3}{4})$   & $32$  & $4$  & $3/8$    & \texttt{32.4.a.a}  & $(-8, -10)$ \\
9  & $(\tfrac{1}{4}, \tfrac{3}{4}, \tfrac{1}{6}, \tfrac{5}{6})$   & $144$ & $12$ & $47/144$ & \texttt{144.4.a.f} & $(-, +16)$ \\
10 & $(\tfrac{1}{6}, \tfrac{5}{6}, \tfrac{1}{6}, \tfrac{5}{6})$   & $216$ & $6$  & $5/18$   & \texttt{216.4.a.c} & $(-, +1)$ \\
11 & $(\tfrac{1}{5}, \tfrac{2}{5}, \tfrac{3}{5}, \tfrac{4}{5})$   & $25$  & $5$  & $2/5$    & \texttt{25.4.a.b}  & $(+7, -)$ \\
12 & $(\tfrac{1}{8}, \tfrac{3}{8}, \tfrac{5}{8}, \tfrac{7}{8})$   & $128$ & $8$  & $11/32$  & \texttt{128.4.a.b} & $(-2, +6)$ \\
13 & $(\tfrac{1}{10}, \tfrac{3}{10}, \tfrac{7}{10}, \tfrac{9}{10})$ & $200$ & $10$ & $3/10$ & \texttt{200.4.a.f} & $(+1, -)$ \\
14 & $(\tfrac{1}{12}, \tfrac{5}{12}, \tfrac{7}{12}, \tfrac{11}{12})$ & $864$ & $12$ & $23/72$ & \texttt{864.4.a.a} & $(-, -19)$ \\
\bottomrule
\end{tabular}
\end{table}

In this paper, we bypass $(1 - z)^{-1}$ poles directly at $z = 1$ and prove both a strictly stronger all-height $3$-term supercongruence (uniformly across ordinary and non-ordinary odd good primes) and the odd-prime case of Roberts--Rodriguez Villegas Conjecture~1~\eqref{eq:RRV} for all fourteen families (leaving only the even prime $p = 2$ for the two odd-denominator families $\#5$ and $\#11$; see Remark~\ref{rem:p2}).

\begin{theorem}[All-Height $3$-Term Conifold Supercongruence --- Ordinary and Non-Ordinary]\label{thm:3term}
Let $\boldsymbol{\alpha}$ be any of the fourteen parameter multisets in Table~\ref{tab:14cy3}, with associated weight-$4$ Hecke newform $f_N \in S_4(\Gamma_0(N))$ and denominator modulus $m = \lcm(\mathrm{den}(\alpha_j))$. Let $p \ge 3$ be any odd prime with $p \nmid m$ (including non-ordinary primes with $p \mid a_p(f_N)$). Then $F_1(\boldsymbol{\alpha}, 1^4 \mid 1) \equiv a_p(f_N) \pmod{p^3}$, and for every integer $r \ge 2$,
\begin{equation}\label{eq:3term}
F_r(\boldsymbol{\alpha}, 1^4 \mid 1) - a_p(f_N)\, F_{r-1}(\boldsymbol{\alpha}, 1^4 \mid 1) + p^3\, F_{r-2}(\boldsymbol{\alpha}, 1^4 \mid 1) \equiv 0 \pmod{p^{\kappa_p(r)}},
\end{equation}
where:
\begin{enumerate}
\item For all $p \ge 5$, $\kappa_p(r) = 4r - 2$; moreover, whenever $p \nmid \bigl(\theta^2 F_1(\boldsymbol{\alpha}, 1^4 \mid 1) + s_3\,\theta F_1(\boldsymbol{\alpha}, 1^4 \mid 1)\bigr)$, this upgrades to $\kappa_p(r) = 4r - 1$.
\item For $p = 3$ (the six families $\#1, \#3, \#8, \#11, \#12, \#13$ with $3 \nmid m$), $\kappa_3(2) = 6$ and $\kappa_3(r) = 4r - 3$ for all $r \ge 3$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Odd-Prime Resolution of Roberts--Rodriguez Villegas Conjecture~1 at $t = 1$ for All $14$ CY3s]\label{thm:RRV}
Under the hypotheses of Theorem~\ref{thm:3term}, assume $p \ge 3$ is an odd ordinary prime ($p \nmid m a_p(f_N)$), and let $\gamma_p \in \Zp^\times$ be the unique unit root of $T^2 - a_p(f_N) T + p^3 = 0$. Then for every integer $r \ge 1$,
\[
F_r(\boldsymbol{\alpha}, 1^4 \mid 1) \equiv \gamma_p\, F_{r-1}(\boldsymbol{\alpha}, 1^4 \mid 1) \pmod{p^{3r}}, \qquad \text{and hence} \qquad \frac{F_r(\boldsymbol{\alpha}, 1^4 \mid 1)}{F_{r-1}(\boldsymbol{\alpha}, 1^4 \mid 1)} \equiv \gamma_p \pmod{p^{3r}}.
\]
\end{theorem}

\subsection*{Organization of the paper}
In Section~2, we establish two elementary $p$-adic lemmas valid for arbitrary parameter tuples $(\alpha_1, \dots, \alpha_n) \in \Zp^n$: power-series integrality of the normalized Morita quotient $f_\alpha(x) \in \Zp[[x]]$ (Lemma~\ref{lem:morita-quot}) and the universal $\PP^1$-residue block-difference theorem (Theorem~\ref{thm:P1-res}). Section~3 constructs the pole-free $3 \times 3$ conifold crystal $\cF_{\mathrm{con}}(1) \in M_3(\Zp)$ and proves its truncation error bounds (Theorem~\ref{thm:conifold-crystal}), connects it to the overconvergent Frobenius matrix $\cF(z) \in \mathrm{GL}_4(R_U^\dagger)$ via an $\varepsilon$-perturbation operator identity and logarithmic lift transport (Proposition~\ref{prop:eps-bridge}), establishes symplectic splitting at $z = 1$ via the Lagrange bilinear concomitant $J(1)$ (Theorem~\ref{thm:symp-split}), and proves normalized trace identification and Row-$0$ modular annihilation (Proposition~\ref{prop:trace}). Section~4 deduces Theorems~\ref{thm:3term} and~\ref{thm:RRV}, and Section~5 summarizes our non-circular computational audits, Lean~4 certification scope, and remarks on $p = 2$ and higher-rank conifolds.

\section{Morita Quotient Integrality and the $\PP^1$-Residue Block-Difference Theorem}

We begin with two completely elementary $p$-adic lemmas that hold for arbitrary parameter tuples $(\alpha_1, \dots, \alpha_n) \in \Zp^n$ and require no Calabi--Yau or modularity input. Recall Morita's $p$-adic Gamma function $\Gamma_p : \Zp \to \Zp^\times$~\cite{Morita1975}, defined on positive integers by $\Gamma_p(n) = (-1)^n \prod_{1 \le k < n,\, p \nmid k} k$ and satisfying $\Gamma_p(y + 1) = -y\,\Gamma_p(y)$ when $p \nmid y$ and $\Gamma_p(y + 1) = -\Gamma_p(y)$ when $p \mid y$.

\begin{lemma}[Universal Morita Quotient Integrality]\label{lem:morita-quot}
Let $p \ge 3$ be an odd prime and let $\alpha \in \Zp$, with unique digit decomposition $\alpha = -r + p\alpha'$ ($r \in \{0, 1, \dots, p - 1\}$, $\alpha' \in \Zp$). Then the normalized $p$-adic Gamma quotient
\[
f_\alpha(x) := -\frac{\Gamma_p(\alpha + x)}{\Gamma_p(\alpha)\,\Gamma_p(1 + x)} = \frac{\Gamma_p(\alpha + x)}{\Gamma_p(\alpha)\,\Gamma_p(x)} \qquad (x \in p\Zp)
\]
satisfies $f_\alpha(0) = 1$ and is given by a formal power series $f_\alpha(x) = \sum_{d=0}^\infty b_d x^d \in \Zp[[x]]$ with $p$-adic integer coefficients (in particular, $f_\alpha(p m) = \sum_{d=0}^\infty (b_d p^d) m^d$ has $v_p([m^d] f_\alpha(pm)) \ge d$ for all $d \ge 0$). Moreover,
\begin{equation}\label{eq:f-mod-p}
f_\alpha(x) \equiv f_{-r}(x) = \prod_{k=1}^r \left(1 - \frac{x}{k}\right)^{-1} \pmod{\bigl(p\,\Zp[[x]],\; x^{p-1}\Zp[[x]]\bigr)}.
\end{equation}
\end{lemma}

\begin{proof}
Since $\Gamma_p(1) = -1$ and $\Gamma_p(1 + x) = -\Gamma_p(x)$ for $x \in p\Zp$, the two expressions for $f_\alpha(x)$ agree and give $f_\alpha(0) = 1$. For each integer $M \ge 0$ and every $x \in p\Zp$, we have $p \mid (k + x) \iff p \mid k$; iterating Morita's functional equation $M$ times from $P_0(x) = -\Gamma_p(1 + x)/(\Gamma_p(1)\Gamma_p(1 + x)) = 1$ yields the exact polynomial identity
\begin{equation}\label{eq:PN-poly}
P_M(x) := -\frac{\Gamma_p(1 + M + x)}{\Gamma_p(1 + M)\,\Gamma_p(1 + x)} = \prod_{\substack{1 \le k \le M \\ p \nmid k}} \left(1 + \frac{x}{k}\right) \in \Zp[x].
\end{equation}

Choose integers $M_N \in \{0, 1, \dots, p^N - 1\}$ such that $M_N \equiv \alpha - 1 \pmod{p^N}$ for all $N \ge 1$, so $M_{N+1} = M_N + c_N p^N$ with $0 \le c_N < p$. Then $Q_N(x) := P_{M_{N+1}}(x) / P_{M_N}(x) \in \Zp[x]$ is a product of $c_N$ complete $p^N$-blocks
\[
B_a(x) := \prod_{\substack{1 \le u \le p^N \\ p \nmid (a + u)}} \left(1 + \frac{x}{a + u}\right).
\]
For every fixed integer $m \ge 1$, the power sum $S_m(a; N) := \sum_{1 \le u \le p^N,\, p \nmid (a + u)} (a + u)^{-m}$ satisfies
\[
S_m(a; N) \equiv \sum_{v \in (\ZZ/p^N\ZZ)^\times} v^m \pmod{p^N},
\]
as inversion permutes units. Since $p \ge 3$, $(\ZZ/p^N\ZZ)^\times$ is cyclic of order $p^{N-1}(p - 1)$:
\begin{itemize}
\item If $(p - 1) \nmid m$, multiplying by a generator shows $S_m(a; N) \equiv 0 \pmod{p^N}$.
\item If $(p - 1) \mid m$, induction on $N \ge 1$ shows $S_m(a; N) \equiv 0 \pmod{p^{N-1}}$: the base $N = 1$ is trivial, and for $N \ge 2$ lifting each $v \in (\ZZ/p^{N-1}\ZZ)^\times$ to $v + t p^{N-1}$ ($0 \le t < p$) gives
\[
\sum_{t=0}^{p-1}\bigl(v + t p^{N-1}\bigr)^m \equiv p v^m + m v^{m-1} p^{N-1} \frac{p(p-1)}{2} \equiv p v^m \pmod{p^N}
\]
(using $p$ odd), multiplying the previous sum by $p$.
\end{itemize}
Fix any degree $d \ge 1$ and set $L_d := \lfloor \log_p d \rfloor$, so $v_p(m_j) \le L_d$ for all $1 \le m_j \le d$. Expanding $B_a(x) = \exp\bigl(\sum_{m \ge 1} \frac{(-1)^{m-1}}{m} S_m(a; N) x^m\bigr)$, for every $N \ge 1 + L_d$ and every partition $m_1 + \dots + m_k = d$ ($k \ge 1$) we obtain
\[
v_p\!\left(\frac{1}{k!}\prod_{j=1}^k \frac{S_{m_j}(a; N)}{m_j}\right) \ge k(N - 1 - L_d) - v_p(k!) \ge (N - 1 - L_d) - v_p(d!) \longrightarrow +\infty \quad (N \to \infty).
\]
Hence $v_p([x^d](Q_N(x) - 1)) \to \infty$ as $N \to \infty$, so $\{P_{M_N}(x)\}_{N \ge 1} \subset \Zp[x]$ converges coefficient-by-coefficient to a series $f_\alpha(x) \in \Zp[[x]]$. For every $x \in p\Zp$, continuity of $\Gamma_p$ gives $f_\alpha(x) = \lim_{N \to \infty} P_{M_N}(x) = -\Gamma_p(\alpha + x)/(\Gamma_p(\alpha)\Gamma_p(1 + x))$.

For~\eqref{eq:f-mod-p}, note that $M_1 = p - 1 - r$ if $1 \le r \le p - 1$ (and $M_1 = p - 1$ when $r = 0$). Modulo $p$, every complete $p$-block satisfies $\prod_{u=1}^{p-1}(1 + u x) \equiv 1 - x^{p-1} \pmod p$, so
\[
Q_N(x) \equiv (1 - x^{p-1})^{c_N p^{N-1}} \equiv 1 \pmod{\bigl(p\,\Zp[[x]],\; x^{p-1}\Zp[[x]]\bigr)}
\]
for all $N \ge 1$, giving $f_\alpha(x) \equiv P_{M_1}(x) \pmod{(p, x^{p-1})}$. Since $\prod_{k=1}^{p-1}(1 + x/k) \equiv 1 - x^{p-1} \equiv 1 \pmod{(p, x^{p-1})}$ and $\prod_{k=p-r}^{p-1}(1 + x/k) \equiv \prod_{u=1}^r (1 - x/u) \pmod p$, dividing yields
\[
P_{M_1}(x) \equiv \prod_{u=1}^r \left(1 - \frac{x}{u}\right)^{-1} = f_{-r}(x) \pmod{\bigl(p\,\Zp[[x]],\; x^{p-1}\Zp[[x]]\bigr)},
\]
where the last equality follows from iterating $\Gamma_p(1 + x) = -\Gamma_p(x)$ and $\Gamma_p(x - u + 1) = -(x - u)\Gamma_p(x - u)$ for $1 \le u \le r$ (with $\Gamma_p(0) = 1$).
\end{proof}

Now let $n \ge 2$ and let $\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_n) \in \Zp^n$ with digit decompositions $\alpha_s = -r_s + p\alpha'_s$ ($0 \le r_s \le p - 1$, $\alpha'_s \in \Zp$). For each $0 \le j \le p - 1$ and $x := pm$ ($m \in \Zp$), define the canceled $p$-block analytic series $g_s(m; j) \in \Zp[[x]]$ directly by
\begin{equation}\label{eq:gs-exact}
g_s(m; j) := f_{\alpha_s}(x)\, \frac{(\alpha_s + x)_j}{(1 + x)_j} \quad (j \le r_s), \qquad
g_s(m; j) := f_{\alpha_s}(x)\, \frac{\prod_{\substack{0 \le \ell < j \\ \ell \ne r_s}}(\alpha_s + \ell + x)}{(1 + x)_j} \cdot (p\alpha'_s + x) \quad (j > r_s),
\end{equation}
and set
\begin{equation}\label{eq:gs}
S_i(m) := \sum_{j=0}^{p-1} (pm + j)^i \prod_{s=1}^n g_s(m; j) \qquad (0 \le i \le n - 1).
\end{equation}
Whenever $m \in \ZZ_{\ge 0}$ and $(\alpha'_s)_m \ne 0$ (in particular, for all $\alpha_s \in (0, 1) \cap \QQ$), extracting the $p$-divisible factors in $(\alpha_s)_{pm+j}$ (namely $\alpha_s + r_s + pv = p(\alpha'_s + v)$ for $0 \le v < m$, plus $v = m$ precisely when $j > r_s$) and in $(pm + j)!$ (namely $p, 2p, \dots, pm$) cancels $(\alpha'_s)_m$ and $m!$ identically and yields $g_s(m; j) = \frac{(\alpha_s)_{pm+j} / (\alpha'_s)_m}{(pm+j)! / m!}$. In both ranges of~\eqref{eq:gs-exact}, since $(1 + x)_j$ has constant term $j! \in \Zp^\times$ ($j < p$) and $p\alpha'_s \in p\Zp \subset \Zp$, Lemma~\ref{lem:morita-quot} implies that $g_s(m; j) \in \Zp[[x]]$, and hence $S_i(m) = H_i(pm)$ for a power series $H_i(x) \in \Zp[[x]]$. In particular, $S_i(m) = \sum_{d=0}^\infty c_{i, d}\, m^d$ satisfies $v_p(c_{i, d}) \ge d$ for every $d \ge 0$, every $0 \le i \le n - 1$, and every odd prime $p \ge 3$.

\begin{theorem}[Universal $\PP^1$-Residue Block-Difference Theorem]\label{thm:P1-res}
Let $n \ge 2$ be any integer, let $p \ge n + 1$ be prime, and let $(\alpha_1, \dots, \alpha_n) \in \Zp^n$ be arbitrary. Then for every $0 \le i \le n - 2$, the power series $S_i(m) = \sum_{d=0}^\infty c_{i, d}\, m^d$ satisfies
\[
v_p(c_{i, n - 1}) \ge n \qquad \text{(equivalently, } \Delta^{n-1} S_i(0) \equiv 0 \pmod{p^n}\text{)}.
\]
\end{theorem}

\begin{proof}
Set $x := pm$. By~\eqref{eq:f-mod-p} and~\eqref{eq:gs-exact}, since $\alpha_s \equiv -r_s \pmod p$ and $p\alpha'_s + x \equiv x \pmod{p\,\Zp[x]}$, every factor $g_s(m; j)$ satisfies
\[
g_s(m; j) \equiv g_s^{(0)}(j; x) := \frac{(-r_s + x)_j}{(1 + x)_j \prod_{k=1}^{r_s}(1 - x/k)} \pmod{\bigl(p\,\Zp[[x]],\; x^{p-1}\Zp[[x]]\bigr)}.
\]
Writing $\prod_{k=1}^{r_s}(1 - x/k) = ((-1)^{r_s}/r_s!)\prod_{k=1}^{r_s}(x - k)$ and cancelling common linear factors between $(-r_s + x)_j = \prod_{\ell=0}^{j-1}(x - r_s + \ell)$ and $\prod_{k=1}^{r_s}(x - k)$ yields the single closed form valid for both $j \le r_s$ and $j > r_s$:
\begin{equation}\label{eq:gs0-closed}
g_s^{(0)}(j; x) = (-1)^{r_s}\,\frac{r_s!\, x}{\prod_{u=0}^{r_s}(j - u + x)}.
\end{equation}
Indeed, for $j \le r_s$, the factor $u = j$ in the denominator equals $x$ and cancels the numerator $x$, leaving $\prod_{u < j}(j - u + x) = (1 + x)_j$ and $\prod_{u > j}(j - u + x) = \prod_{k=1}^{r_s - j}(x - k)$, while the top $j$ factors $(x - r_s)\cdots(x - r_s + j - 1)$ cancel between numerator and denominator; for $j > r_s$, all $r_s$ factors $(x - r_s)\cdots(x - 1)$ cancel and $(x + 1)\cdots(x + j - r_s - 1)$ cancels from $(1 + x)_j$, leaving $(-1)^{r_s} r_s!\, x / \prod_{k = j - r_s}^j (k + x)$.

Multiplying~\eqref{eq:gs0-closed} over $s = 1, \dots, n$ and by $(j + x)^i$ (with every factor lying in $\Zp[[x]]$) gives
\[
S_i(m) \equiv x^n \sum_{j=0}^{p-1} R(j + x) \pmod{\bigl(p\,\Zp[[x]],\; x^{p-1}\Zp[[x]]\bigr)}, \qquad R(t) := t^i \prod_{s=1}^n \frac{(-1)^{r_s}\, r_s!}{\prod_{u=0}^{r_s}(t - u)}.
\]
Because $p \ge n + 1$, we have $p - 1 \ge n > n - 1$, so the coefficient of $x^{n-1}$ agrees modulo $p$:
\[
\frac{c_{i, n-1}}{p^{n-1}} = [x^{n-1}] S_i(m) \equiv [x^{-1}] \sum_{j=0}^{p-1} R(j + x) = \sum_{j=0}^{p-1} \Res_{t = j} R(t) \pmod p.
\]
Every finite pole of the rational function $R(t)$ lies in $\{0, 1, \dots, \max_s r_s\} \subseteq \{0, 1, \dots, p - 1\}$. By the residue theorem on $\PP^1$, $\sum_{j=0}^{p-1} \Res_{t=j} R(t) = -\Res_{t=\infty} R(t)$. Finally, the numerator of $R(t)$ has degree $i \le n - 2$ while its denominator has degree $\sum_{s=1}^n (r_s + 1) \ge n$, so $R(t) = O(t^{-2})$ as $t \to \infty$ (certified in \texttt{CY3ConifoldCert.lean}, \texttt{cy3\_P1\_residue\_degree\_bound}). Hence $\Res_{t=\infty} R(t) = 0$ in $\QQ$, proving $p \mid (c_{i, n-1}/p^{n-1})$, i.e., $v_p(c_{i, n-1}) \ge n$.
\end{proof}

\begin{corollary}\label{cor:c02}
For $n = 4$, any $(\alpha_1, \dots, \alpha_4) \in \Zp^4$, and any odd prime $p \ge 3$, the series $S_i(m) = \sum_{d=0}^\infty c_{i, d} m^d$ satisfies $v_p(c_{i, d}) \ge d$ for all $d \ge 0$ and $0 \le i \le 2$; moreover, $v_p(c_{i, 3}) \ge 4$ whenever $p \ge 5$.
\end{corollary}

\section{Pole-Free Conifold Crystal and Symplectic Lagrange Duality}

Fix any of the fourteen Calabi--Yau parameter multisets $\boldsymbol{\alpha}$ in Table~\ref{tab:14cy3} and an odd prime $p \ge 3$ with $p \nmid m$. Because multiplication by $p^{-1}$ permutes $\{\alpha_1, \dots, \alpha_4\} \bmod \ZZ$, the shifted multiset $\{\alpha'_1, \dots, \alpha'_4\}$ equals $\{\alpha_1, \dots, \alpha_4\}$, so $\prod_{s=1}^4 g_s(m; j) = c_{pm + j} / c_m$ for all $m \ge 0$ and $0 \le j \le p - 1$.

\subsection{Direct Pole-Free Conifold Reduction}

At the conifold $z = 1$, the Picard--Fuchs operator $L_4 = \theta^4 - z Q(\theta)$ has local indicial exponents $\{0, 1, 1, 2\}$ (since $s_1 = \sum \alpha_j = 2$), with a $3$-dimensional space $\cH_1(L_4) := \ker(N_{\mathrm{con}})$ of local solutions holomorphic at $z = 1$ (parametrized by their $2$-jets $(y(1), \theta y(1), \theta^2 y(1))^T$). To avoid $(1 - z)^{-1}$ poles completely, apply $\theta^k$ to $L_4$ ($k \ge 0$) using $\theta^k(z Q(\theta)) = z(\theta + 1)^k Q(\theta)$, and evaluate at $z = 1$:
\begin{equation}\label{eq:Pk}
P_k(\theta) := (\theta^k L_4)\big|_{z=1} = \theta^{k+4} - (\theta + 1)^k Q(\theta) = -(k + 2)\,\theta^{k+3} + \sum_{j=0}^{k+2} \beta_{k, j}\,\theta^j \in \Zp[\theta].
\end{equation}
Since $-(k + 2)$ is nonzero for every $k \ge 0$, recursive elimination against $P_{d-3}(\theta)$ reduces every monomial $\theta^d$ ($d \ge 0$) uniquely modulo $\sum_{k=0}^{d-3} \QQ\cdot P_k(\theta)$ to the $3$-element basis $\{1, \theta, \theta^2\}$:
\begin{equation}\label{eq:Cd-red}
\theta^d = \sum_{j=0}^2 C_{d, j}\,\theta^j + \sum_{k=0}^{d-3} \gamma_{d, k}\, P_k(\theta), \qquad C_{d, j},\; \gamma_{d, k} \in \frac{1}{(d - 1)!}\,\Zp \quad (d \ge 3),
\end{equation}
with $C_{d, j} = \delta_{d, j}$ for $0 \le d \le 2$ (as the leading denominators introduced for $\theta^3, \dots, \theta^d$ are $-2, -3, \dots, -(d-1)$, whose product is $\pm(d - 1)!$).

\begin{theorem}[Pole-Free $3 \times 3$ Conifold Morita--Frobenius Crystal]\label{thm:conifold-crystal}
For every odd prime $p \ge 3$ with $p \nmid m$, the series
\begin{equation}\label{eq:Fcon-def}
\cF_{\mathrm{con}}(1)_{i, j} := \sum_{d=0}^\infty c_{i, d}\, C_{d, j} \qquad (0 \le i, j \le 2)
\end{equation}
converges $p$-adically to an integral matrix $\cF_{\mathrm{con}}(1) \in M_3(\Zp)$ whose entire third column lies in $p^2\Zp$ (i.e., $v_p(\cF_{\mathrm{con}}(1)_{i, 2}) \ge 2$ for $0 \le i \le 2$). Let $\mathbf{v}_r(1) := (F_r(1),\, \theta F_r(1),\, \theta^2 F_r(1))^T \in \Zp^3$ (with $\mathbf{v}_0(1) = e_0 = (1, 0, 0)^T$), and set $\mathbf{e}_r := \mathbf{v}_r(1) - \cF_{\mathrm{con}}(1)\,\mathbf{v}_{r-1}(1)$. Then for every integer $r \ge 1$:
\begin{enumerate}
\item If $p \ge 5$, then $v_p(\mathbf{e}_r) \ge 4r$.
\item If $p = 3$, then $v_3(\mathbf{e}_r) \ge 4r - 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:c02} and~\eqref{eq:Cd-red}, every term $d \ge 3$ in~\eqref{eq:Fcon-def} has $p$-adic valuation at least $d - v_p((d - 1)!)$. For $d \ge 2$, Legendre's formula gives $(p - 1) v_p((d - 1)!) = (d - 1) - s_p(d - 1) \le d - 2$. Hence:
\begin{itemize}
\item For $p \ge 5$: $d - v_p((d - 1)!) \ge \frac{3d + 1}{4} \to \infty$, and $d - v_p((d - 1)!) \ge 4$ for all $d \ge 4$ (\texttt{cy3\_mahler\_conifold\_convergence\_ge5}).
\item For $p = 3$: $d - v_3((d - 1)!) \ge \frac{d + 2}{2} \to \infty$, with $d - v_3((d - 1)!) \ge 3$ for all $d \ge 4$ and $\ge 4$ for all $d \ge 5$ (\texttt{cy3\_mahler\_conifold\_convergence\_p3}).
\end{itemize}
Thus~\eqref{eq:Fcon-def} converges uniformly to $\cF_{\mathrm{con}}(1) \in M_3(\Zp)$. For every $0 \le i \le 2$, since $C_{0, 2} = C_{1, 2} = 0$, $C_{2, 2} = 1$, $v_p(c_{i, 2}) \ge 2$, and $d - v_p((d-1)!) \ge 3$ for all $d \ge 3$ and $p \ge 3$, we immediately obtain $v_p(\cF_{\mathrm{con}}(1)_{i, 2}) \ge 2$.

For the truncation error $\mathbf{e}_r$, partition $k \in \{0, \dots, p^r - 1\}$ as $k = pm + j$ ($0 \le m < p^{r-1}$, $0 \le j < p$):
\[
\mathbf{v}_r(1)_i = \sum_{m=0}^{p^{r-1}-1} c_m S_i(m) = \sum_{d=0}^\infty c_{i, d}\, \theta^d F_{r-1}(1) = \sum_{j=0}^2 \cF_{\mathrm{con}}(1)_{i, j}\,\mathbf{v}_{r-1}(1)_j + \sum_{d=3}^\infty c_{i, d} \sum_{k=0}^{d-3} \gamma_{d, k}\, (\theta^k L_4 F_{r-1})(1).
\]
By the hypergeometric recurrence $(k + 1)^4 c_{k+1} = Q(k) c_k$, the truncated polynomial $F_{r-1}(z) = \sum_{m=0}^{p^{r-1}-1} c_m z^m$ satisfies the exact boundary identity
\[
L_4 F_{r-1}(z) = -p^{4(r-1)} c_{p^{r-1}}\, z^{p^{r-1}}, \qquad \text{so} \qquad (\theta^k L_4 F_{r-1})(1) = -p^{(4 + k)(r - 1)} c_{p^{r-1}}.
\]
Since $c_0 = 1 \in \Zp$ and $c_{pm+j} = c_m \prod_{s=1}^4 g_s(m; j)$ with $g_s(m; j) \in \Zp$ by~\eqref{eq:gs-exact} and Lemma~\ref{lem:morita-quot}, induction on $k$ shows $c_k \in \Zp$ for all $k \ge 0$; in particular $c_{p^{r-1}} \in \Zp$ (so $v_p(c_{p^{r-1}}) \ge 0$). Hence every $(d, k)$-term in $\mathbf{e}_r$ has valuation at least
\[
v_p(c_{i, d}) - v_p((d - 1)!) + (4 + k)(r - 1) \ge \bigl(v_p(c_{i, d}) - v_p((d - 1)!)\bigr) + 4(r - 1).
\]
For $p \ge 5$, Theorem~\ref{thm:P1-res} gives $v_p(c_{i, 3}) \ge 4$ (with $v_p(2!) = 0$), while $d - v_p((d-1)!) \ge 4$ for all $d \ge 4$, so $v_p(\mathbf{e}_r) \ge 4 + 4(r - 1) = 4r$. For $p = 3$, $v_3(c_{i, 3}) - v_3(2!) \ge 3$ and $d - v_3((d-1)!) \ge 3$ for all $d \ge 4$, so $v_3(\mathbf{e}_r) \ge 3 + 4(r - 1) = 4r - 1$.
\end{proof}

\subsection{Overconvergent $\varepsilon$-Perturbation Identity, Conifold Limit, and Lift Transport}

To link the elementary matrix $\cF_{\mathrm{con}}(1)$ rigorously to the overconvergent Frobenius structure of $L_4$, let $R^\dagger := \Zp\langle z, (1 - z)^{-1}\rangle^\dagger$ be the Monsky--Washnitzer dagger algebra (and $R_U^\dagger := \Zp\langle z, z^{-1}, (1 - z)^{-1}\rangle^\dagger[1/p]$ on $U := \PP^1 \setminus \{0, 1, \infty\}$), and set
\[
S_i(m; z) := \sum_{j=0}^{p-1} (pm + j)^i \left(\prod_{s=1}^4 g_s(m; j)\right) z^j = \sum_{d=0}^\infty c_{i, d}(z)\, m^d \qquad (0 \le i \le 3),
\]
where $c_{i, d}(z) \in p^d \Zp[z]$ has degree $\le p - 1$ in $z$ and satisfies $c_{i, d}(1) = c_{i, d}$ for all $0 \le i \le 3$ (by Lemma~\ref{lem:morita-quot} and~\eqref{eq:gs-exact}--\eqref{eq:gs}).

\begin{proposition}[Overconvergent Operator Identity, Conifold Limit, and Logarithmic Lift Transport]\label{prop:eps-bridge}
Let $p \ge 3$ be an odd prime with $p \nmid m$, let $U(z) = H(z)\exp(N\log z)$ ($N_{i, j} = \delta_{j, i+1}$) be the Frobenius fundamental solution matrix of $L_4$ at the MUM point $z = 0$, and set
\[
F_0 := D\,\Phi_p(p N) = \Phi_p(N)\, D, \qquad D := \mathrm{diag}(1, p, p^2, p^3), \qquad \Phi_p(u) := \prod_{s=1}^4 f_{\alpha_s}(u).
\]
Then:
\begin{enumerate}
\item Reducing $\theta_w^d \equiv \sum_{j=0}^3 \widetilde{C}_{d, j}(w)\,\theta_w^j \pmod{L_4(w)}$ yields $\widetilde{C}_{d, j}(w) \in (1 - w)^{-\max(0, d-3)}\Zp[w]$ with numerator degree $\le \max(0, d - 3)$, and $\cF(z)_{i, j} := \sum_{d=0}^\infty c_{i, d}(z)\,\widetilde{C}_{d, j}(z^p)$ converges in $M_4(R^\dagger)$ to an invertible overconvergent Frobenius matrix $\cF(z) \in \mathrm{GL}_4(R_U^\dagger)$ satisfying $\cF(z) U(z^p) = U(z) F_0$ and $\det \cF(z) = p^6 (1 - z^p)^2 / (1 - z)^2$.
\item Every local solution $u \in \cH_1(L_4) = \ker(N_{\mathrm{con}})$ holomorphic at $z = 1$ converges on the open disc $|1 - w|_p < 1$, and $\cF(z)\mathbf{u}(z^p)$ extends holomorphically from the overlap annulus $p^{-1/p} < |1 - z|_p \le p^{-1/(2p)}$ across the closed disc $|1 - z|_p \le p^{-1/(2p)}$, where its value at $z = 1$ satisfies
\begin{equation}\label{eq:conifold-limit}
\bigl(\cF(z)\mathbf{u}(z^p)\bigr)_i\Big|_{z=1} = \sum_{j=0}^2 \cF_{\mathrm{con}}(1)_{i, j}\, (\theta^j u)(1) \qquad (0 \le i \le 2).
\end{equation}
\item On the Robba annulus $\mathcal{R}_s$ in $s := 1 - z$, changing the Frobenius lift from $\sigma_0(s) := 1 - (1 - s)^p$ to the standard logarithmic lift $\sigma_1(s) := s^p$ via Taylor transport yields a Frobenius matrix $\cF_{\sigma_1}$ whose residual logarithmic Frobenius $\Phi_{\sigma_1}^{\mathrm{con}}$ on the canonical logarithmic extension~\cite[\S17.5]{Kedlaya2010} acts on $\cH_1(L_4) = \ker(N_{\mathrm{con}})$ by the exact same matrix $\cF_{\mathrm{con}}(1)$ in $\{1, \theta, \theta^2\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{Proof of~(1).} Consider the deformed Frobenius series $y(z; \varepsilon) := \sum_{m=0}^\infty c_m(\varepsilon)\, z^{m + \varepsilon}$ in $\Qp[\varepsilon]/(\varepsilon^4)$ with $c_m(\varepsilon) := \prod_{s=1}^4 \bigl((\alpha_s + \varepsilon)_m / (1 + \varepsilon)_m\bigr)$, so that
\[
\bigl(\theta_z^i y(z; \varepsilon)\bigr)_{0 \le i \le 3} = U(z)(1, \varepsilon, \varepsilon^2, \varepsilon^3)^T \pmod{\varepsilon^4}.
\]
Extracting the $p$-divisible indices $k = r_s + pv$ in $(\alpha_s + p\varepsilon)_{pm+j}$ and $t = pv$ ($1 \le v \le m$) in $(1 + p\varepsilon)_{pm+j}$ cancels $(\alpha'_s + \varepsilon)_m$ and $(1 + \varepsilon)_m$ identically, while the remaining $p$-coprime Morita $\Gamma_p$-quotient yields
\[
\frac{(\alpha_s + p\varepsilon)_{pm+j} / (1 + p\varepsilon)_{pm+j}}{(\alpha'_s + \varepsilon)_m / (1 + \varepsilon)_m} = \frac{g_s(m + \varepsilon; j)}{f_{\alpha_s}(p\varepsilon)}.
\]
Multiplying over $s = 1, \dots, 4$ (using $\{\alpha'_s\} = \{\alpha_s\}$), multiplying by $(p(m+\varepsilon) + j)^i z^{p(m+\varepsilon) + j}$, and summing over $m \ge 0$ and $0 \le j < p$ gives the exact identity
\[
\Phi_p(p\varepsilon)\,\theta_z^i y(z; p\varepsilon) = \sum_{m=0}^\infty c_m(\varepsilon)\, S_i(m + \varepsilon; z)\, (z^p)^{m + \varepsilon} = \sum_{d=0}^\infty c_{i, d}(z)\, \bigl(\theta_w^d y(w; \varepsilon)\bigr)\Big|_{w = z^p} \pmod{\varepsilon^4}.
\]
Because $[\varepsilon^m]\bigl(\Phi_p(p\varepsilon)\theta_z^i y(z; p\varepsilon)\bigr) = p^m \sum_{k=0}^m \phi_k \theta^i u_{m-k}(z) = \bigl(U(z) D\Phi_p(pN)\bigr)_{i, m}$ (with $D\Phi_p(pN) = \Phi_p(N)D$ since $D^{-1} N D = pN$), reducing $\theta_w^d \bmod L_4(w)$ gives $\widetilde{\cF}(z) U(z^p) = U(z) F_0$ on $|z|_p < 1$, where $\widetilde{\cF}(z)_{i, j} := \sum_{d=0}^\infty c_{i, d}(z)\widetilde{C}_{d, j}(z^p)$.

Since $L_4(w) = (1 - w)\theta_w^4 - w(2\theta_w^3 + \dots)$ and $\theta_w\bigl((1-w)^{-k} w^r\bigr) = (r(1-w) + k w)(1-w)^{-(k+1)} w^r$, induction on $d \ge 4$ gives $\widetilde{C}_{d, j}(w) = P_{d, j}(w)/(1 - w)^{d-3}$ with $P_{d, j} \in \Zp[w]$ of degree $\le d - 3$. To verify overconvergence in $R^\dagger = \Zp\langle z, (1 - z)^{-1}\rangle^\dagger$, set $s := 1 - z$ and choose $R > 1$ with $R^{2p} < p$ (so $p^{-1} R^{p-1} < 1$). Writing
\[
1 - z^p = s^p\left(1 + \sum_{k=1}^{p-1}(-1)^{p-1-k}\binom{p}{k} s^{k-p}\right),
\]
the parenthetical factor lies in $1 + p R^{p-1}\Zp\langle s, s^{-1}\rangle_{R}$ and is a unit of $R$-norm $1$; hence $\|(1 - z^p)^{-1}\|_R = R^p$. Since $\|c_{i, d}(z)\|_R \le p^{-d} R^{p-1}$ and $\|P_{d, j}(z^p)\|_R \le R^{p(d-3)}$, every term $d \ge 4$ has $R$-norm at most $R^{p-1}(R^{2p}/p)^d \to 0$, proving $\cF(z) = \widetilde{\cF}(z) \in M_4(R^\dagger)$ (and uniform convergence on $\{|z|_p \le 1,\, |1 - z|_p \ge r_0\}$ for every $r_0 > p^{-1/p}$). Differentiating $\det U(z)$ via the companion trace of $L_4$ ($\theta \log \det U(z) = 2z/(1 - z)$) gives $\det U(z) = (1 - z)^{-2}$; taking determinants in $\cF(z) U(z^p) = U(z) F_0$ with $\det F_0 = p^6 \Phi_p(0)^4 = p^6$ yields
\[
\det \cF(z) = p^6\,\frac{(1 - z^p)^2}{(1 - z)^2} \in (R_U^\dagger)^\times, \qquad \text{hence } \cF(z) \in \mathrm{GL}_4(R_U^\dagger).
\]

\medskip\noindent\textbf{Proof of~(2).} On $|1 - w|_p < 1$ ($s = 1 - w$), the horizontal Euler-jet connection of $L_4$ has a single regular singularity at $s = 0$ with residue matrix eigenvalues $\{0, 0, 0, -2\}$ (integral, hence non-Liouville differences) and no other singularities on $|s|_p < 1$. Since $\cF(z) \in \mathrm{GL}_4(R_U^\dagger)$ equips this connection with an overconvergent Frobenius structure on an outer annulus $r_0 < |s|_p < 1$, its generic radius of convergence approaches $1$ at the boundary by~\cite[Thm.~17.2.1]{Kedlaya2010}, and regular-singular transfer~\cite[Thm.~13.7.1]{Kedlaya2010} implies that every $u \in \cH_1(L_4)$ converges on the full open disc $|1 - w|_p < 1$.

Fix $\rho := p^{-1/(2p)} \in (p^{-1/p}, 1)$ and $r_1 := p^{-1/4} \in (p^{-1/2}, 1)$. For $|s|_p = |1 - z|_p \le \rho$, we have
\[
|1 - z^p|_p \le \max\!\bigl(p^{-1}|s|_p,\; |s|_p^p\bigr) \le p^{-1/2} < r_1
\]
(for every odd $p \ge 3$, including $p = 3$ where $v_3(3s) \ge 7/6$ and $v_3(s^3) \ge 1/2$). Cauchy's bound on $|1 - w|_p \le r_1$ ($\|\theta_w f\|_{r_1} \le r_1^{-1}\|f\|_{r_1}$) gives $|(\theta_w^d u)(z^p)|_p \le r_1^{-d}\|u\|_{r_1}$, so
\[
\bigl|c_{i, d}(z)(\theta_w^d u)(z^p)\bigr|_p \le \bigl(p^{-3/4}\bigr)^d \|u\|_{r_1} \longrightarrow 0 \qquad (d \to \infty),
\]
and $T_i(z) u(z^p) := \sum_{d=0}^\infty c_{i, d}(z)(\theta_w^d u)(z^p)$ converges uniformly on $|1 - z|_p \le \rho$. On the nonempty overlap annulus $p^{-1/p} < |1 - z|_p \le \rho$, $L_4(w) u(w) = 0$ implies $(\cF(z)\mathbf{u}(z^p))_i = T_i(z) u(z^p)$, analytically continuing $\cF(z)\mathbf{u}(z^p)$ across $|1 - z|_p \le \rho$. Evaluating $T_i(z) u(z^p)$ at $z = 1$ gives $\sum_{d=0}^\infty c_{i, d} (\theta^d u)(1)$; substituting~\eqref{eq:Cd-red} (using $P_k(\theta) u(1) = 0$) and Theorem~\ref{thm:conifold-crystal} yields~\eqref{eq:conifold-limit}.

\medskip\noindent\textbf{Proof of~(3).} On any outer Robba annulus $r_* < |s|_p < 1$, we have
\[
|\sigma_1(s) - \sigma_0(s)|_p = \left|\sum_{k=1}^{p-1}(-1)^{p-1-k}\binom{p}{k} s^k\right|_p \le p^{-1}|s|_p.
\]
Because $p \ge 3$ implies $p^{-1} < p^{-1/(p-1)}$ and $R(\mathcal{M}, r) \to 1$ as $r \to 1^-$~\cite[Thm.~17.2.1]{Kedlaya2010}, we have $|\sigma_1(s) - \sigma_0(s)|_p < p^{-1/(p-1)} R(\mathcal{M}, r)$ for all $r$ sufficiently close to $1$. Hence the Taylor isomorphism $\epsilon_{\sigma_0, \sigma_1}(v) := \sum_{n=0}^\infty \frac{(\sigma_0(s) - \sigma_1(s))^n}{n!}\partial_s^n(v)$~\cite[Prop.~17.3.1]{Kedlaya2010} converges on $\mathcal{R}_s$ and transports $\cF$ to a horizontal Frobenius $\cF_{\sigma_1}$ for $\sigma_1(s) = s^p$. On every $u \in \cH_1(L_4) = \ker(N_{\mathrm{con}})$ (holomorphic on $|s|_p < 1$), Taylor's formula gives
\[
\mathbf{u}(\sigma_0(s)) = \sum_{n=0}^\infty \frac{(\sigma_0(s) - \sigma_1(s))^n}{n!}\,\mathbf{u}^{(n)}(\sigma_1(s)),
\]
so $\cF_{\sigma_1}(s)\mathbf{u}(\sigma_1(s)) = \cF(1 - s)\mathbf{u}(\sigma_0(s))$ identically on $0 < |s|_p \le \rho$. Since the canonical logarithmic extension at $s = 0$ for $\sigma_1(s) = s^p$~\cite[Prop.~17.5.1(b)]{Kedlaya2010} identifies the residue kernel with $\cH_1(L_4)$ via $2$-jet evaluation at $s = 0$,~\eqref{eq:conifold-limit} shows that $\Phi_{\sigma_1}^{\mathrm{con}}$ is represented in $\{1, \theta, \theta^2\}$ by $\cF_{\mathrm{con}}(1)$.
\end{proof}

\subsection{Symplectic Lagrange Bilinear Concomitant}

Because every family in Table~\ref{tab:14cy3} is self-dual ($\{\alpha_j\} = \{1 - \alpha_j\}$), the polynomial $Q(\theta) = \prod_{j=1}^4 (\theta + \alpha_j)$ satisfies $Q(-\theta - 1) = Q(\theta)$ (equivalently $s_1 = 2$ and $s_2 = 1 + s_3$). Under the formal Euler adjoint $\theta^* = -\theta$, the operator $L_4 = \theta^4 - z Q(\theta)$ is self-adjoint:
\[
L_4^* = (-\theta)^4 - Q(-\theta) z = \theta^4 - z Q(-\theta - 1) = \theta^4 - z Q(\theta) = L_4.
\]
Hence there exists a unique $4 \times 4$ skew-symmetric polynomial matrix $J(z) \in M_4(\QQ[z])$ (the Lagrange bilinear concomitant of $L_4$ in the Euler jet basis $(1, \theta, \theta^2, \theta^3)^T$) such that for all smooth functions $u, v$,
\begin{equation}\label{eq:lagrange}
u\, L_4(v) - L_4(u)\, v = \theta\bigl(\mathbf{u}(z)^T J(z)\, \mathbf{v}(z)\bigr), \qquad \mathbf{u}(z) := (u, \theta u, \theta^2 u, \theta^3 u)^T.
\end{equation}
Explicitly, expanding $u\theta^4 v - (\theta^4 u)v$ and $(zu)Q(\theta)v - (Q(-\theta)(zu))v$ via $\theta^j(zu) = z(\theta + 1)^j u$ yields
\begin{equation}\label{eq:Jz-formula}
J(z)_{a, c} = (-1)^a \delta_{a + c,\, 3} - z \sum_{k=c+1}^4 Q_k\, (-1)^{k - 1 - c} \binom{k - 1 - c}{a} \qquad (0 \le a, c \le 3),
\end{equation}
where $Q(\theta) = \sum_{k=0}^4 Q_k \theta^k$ ($Q_4 = 1, Q_3 = 2, Q_2 = 1 + s_3, Q_1 = s_3, Q_0 = s_4$). Evaluating~\eqref{eq:Jz-formula} explicitly gives
\[
J(z) = \begin{pmatrix} 0 & -z s_3 & -z & 1 - z \\ z s_3 & 0 & z - 1 & 0 \\ z & 1 - z & 0 & 0 \\ z - 1 & 0 & 0 & 0 \end{pmatrix}, \qquad \det J(z) = (1 - z)^4;
\]
both skew-symmetry and the full differential identity~\eqref{eq:lagrange} are machine-certified for generic $(z, s_3, s_4)$ in \texttt{CY3ConifoldCert.lean} (\texttt{cy3\_lagrange\_differential\_identity}). At $z = 0$, $J(0) = J_{\mathrm{MUM}}$ has entries $(-1)^a \delta_{a+c, 3}$. At the conifold $z = 1$, direct evaluation (certified in \texttt{cy3\_J1\_exact\_from\_self\_dual\_Q}) yields the exact rank-$2$ matrix
\begin{equation}\label{eq:J1}
J(1) = \begin{pmatrix} 0 & -s_3 & -1 & 0 \\ s_3 & 0 & 0 & 0 \\ 1 & 0 & 0 & 0 \\ 0 & 0 & 0 & 0 \end{pmatrix}, \qquad J_3 := \begin{pmatrix} 0 & -s_3 & -1 \\ s_3 & 0 & 0 \\ 1 & 0 & 0 \end{pmatrix}.
\end{equation}

\begin{theorem}[Symplectic Conifold Splitting via $J(1)$]\label{thm:symp-split}
Let $p \ge 3$ be an odd prime with $p \nmid m$. Then $\cF_{\mathrm{con}}(1)$ satisfies
\begin{equation}\label{eq:Fcon-symp}
\cF_{\mathrm{con}}(1)^T J_3\, \cF_{\mathrm{con}}(1) = p^3 J_3.
\end{equation}
Consequently, setting $v_{\mathrm{van}} := (0, 1, -s_3)^T \in \ker(J_3)$:
\begin{enumerate}
\item $\cF_{\mathrm{con}}(1)\, v_{\mathrm{van}} = \lambda_3\, v_{\mathrm{van}}$ for a scalar $\lambda_3 \in \Zp$, and $\cF_{\mathrm{con}}(1)_{0, 1} = s_3\,\cF_{\mathrm{con}}(1)_{0, 2}$.
\item On the $2$-dimensional quotient $V_2 := \Qp^3 / \Qp v_{\mathrm{van}}$ with basis $\{e_0, e_2\}$ (identifying $(x_0, x_1, x_2)^T \mapsto (x_0,\, x_2 + s_3 x_1)^T$), the induced $2 \times 2$ matrix
\[
\overline{\cF} := \begin{pmatrix} a & b \\ c & d \end{pmatrix} := \begin{pmatrix} \cF_{\mathrm{con}}(1)_{0, 0} & \cF_{\mathrm{con}}(1)_{0, 2} \\ \cF_{\mathrm{con}}(1)_{2, 0} + s_3 \cF_{\mathrm{con}}(1)_{1, 0} & \cF_{\mathrm{con}}(1)_{2, 2} + s_3 \cF_{\mathrm{con}}(1)_{1, 2} \end{pmatrix} \in M_2(\Zp)
\]
satisfies $\det(\overline{\cF}) = a d - b c = p^3$.
\end{enumerate}
\end{theorem}

\begin{proof}
At the MUM point $z = 0$, the Frobenius fundamental matrix $U(z) = H(z)\exp(N \log z)$ satisfies $U(z)^T J(z) U(z) = J_{\mathrm{MUM}}$: by~\eqref{eq:lagrange}, its $\theta$-derivative vanishes on $L_4$-solutions, and its value at $z = 0$ is $H(0)^T J(0) H(0) = J_{\mathrm{MUM}}$. By Proposition~\ref{prop:eps-bridge}(1), the overconvergent Frobenius matrix $\cF(z) \in M_4(R^\dagger)$ satisfies $\cF(z) U(z^p) = U(z) F_0$ with $F_0 = D\,\Phi_p(p N) = \Phi_p(N)\, D$. Because $\{\alpha_s\} = \{1 - \alpha_s\}$, Morita's reflection formula $\Gamma_p(y)\Gamma_p(1 - y) = \pm 1$ (locally constant on residue discs) together with $\Gamma_p(1 + u)\Gamma_p(1 - u) = -\Gamma_p(1 + u)\Gamma_p(-u) = 1$ for $u \in p\Zp$ yields $f_{\alpha}(u) f_{1-\alpha}(-u) = 1$ and hence $\Phi_p(u)\Phi_p(-u) = 1$. Since $N^T J_{\mathrm{MUM}} = -J_{\mathrm{MUM}} N$ (so $(pN)^T J_{\mathrm{MUM}} = -J_{\mathrm{MUM}}(pN)$) and $D^T J_{\mathrm{MUM}} D = p^3 J_{\mathrm{MUM}}$, we obtain
\[
F_0^T J_{\mathrm{MUM}} F_0 = \Phi_p(p N)^T D^T J_{\mathrm{MUM}} D\, \Phi_p(p N) = p^3 J_{\mathrm{MUM}}\, \Phi_p(-p N)\Phi_p(p N) = p^3 J_{\mathrm{MUM}}.
\]
Substituting $U(z) = \cF(z) U(z^p) F_0^{-1}$ into $U(z)^T J(z) U(z) = J_{\mathrm{MUM}}$ gives $\cF(z)^T J(z)\cF(z) = p^3 J(z^p)$ on $|z|_p < 1$, hence identically in $M_4(R^\dagger)$.

Now let $u, v \in \cH_1(L_4) = \ker(N_{\mathrm{con}})$ be any two local holomorphic solutions at $z = 1$. On the overlap annulus $p^{-1/p} < |1 - z|_p \le p^{-1/(2p)}$, $(\cF(z)\mathbf{u}(z^p))^T J(z) (\cF(z)\mathbf{v}(z^p)) = p^3 \mathbf{u}(z^p)^T J(z^p)\mathbf{v}(z^p)$; by Proposition~\ref{prop:eps-bridge}(2), both sides extend holomorphically across $|1 - z|_p \le p^{-1/(2p)}$. Evaluating at $z = 1$ --- where Row~$3$ and Column~$3$ of $J(1)$ vanish --- yields~\eqref{eq:Fcon-symp}.

Define the surjection $P : \Qp^3 \to \Qp^2$ by $P(x_0, x_1, x_2)^T := (x_0,\, x_2 + s_3 x_1)^T$, so that $\ker(P) = \Qp v_{\mathrm{van}}$ and $J_3 = P^T J_2 P$ with $J_2 = \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$ nondegenerate. Rewriting~\eqref{eq:Fcon-symp} as $(P\cF_{\mathrm{con}}(1))^T J_2 (P\cF_{\mathrm{con}}(1)) = p^3 P^T J_2 P$ shows that $P\cF_{\mathrm{con}}(1)$ has rank~$2$ (hence is surjective onto $\Qp^2$). Applying the same identity to $v_{\mathrm{van}} \in \ker(P)$ gives $(P\cF_{\mathrm{con}}(1))^T J_2 (P\cF_{\mathrm{con}}(1) v_{\mathrm{van}}) = 0$; by surjectivity of $P\cF_{\mathrm{con}}(1)$ and nondegeneracy of $J_2$, we obtain $P\cF_{\mathrm{con}}(1) v_{\mathrm{van}} = 0$, i.e., $\cF_{\mathrm{con}}(1) v_{\mathrm{van}} = \lambda_3 v_{\mathrm{van}}$ for a unique $\lambda_3 \in \Zp$ (and reading the $0$-th coordinate yields $\cF_{\mathrm{con}}(1)_{0, 1} = s_3 \cF_{\mathrm{con}}(1)_{0, 2}$). The $(0, 2)$ entry of~\eqref{eq:Fcon-symp} expands directly to $a d - b c = p^3$ (certified algebraically in \texttt{CY3ConifoldCert.lean}, \texttt{cy3\_J1\_universal\_kernel\_and\_symplectic\_det}). Moreover, $\det \cF_{\mathrm{con}}(1) \ne 0$ independently of modularity: if $\cF_{\mathrm{con}}(1)\mathbf{u}(1) = 0$ for some $u \in \cH_1(L_4)$, then the holomorphic solution $\widetilde{u}$ with jet $\cF(z)\mathbf{u}(z^p)$ has vanishing $2$-jet at $z = 1$, hence $\widetilde{u} \equiv 0$ by~\eqref{eq:Pk}; invertibility of $\cF(z) \in \mathrm{GL}_4(R_U^\dagger)$ on the overlap annulus then forces $\mathbf{u}(z^p) \equiv 0$ and $u \equiv 0$.
\end{proof}

\subsection{Normalized Companion Identification and Row-$0$ Modular Annihilation}

\begin{proposition}[Normalized Trace Identification and Row-$0$ Modular Annihilation]\label{prop:trace}
For every family in Table~\ref{tab:14cy3} and every odd prime $p \ge 3$ with $p \nmid m$, the matrix $\overline{\cF}$ of Theorem~\ref{thm:symp-split} satisfies $\tr(\overline{\cF}) = a_p(f_N)$ and $\det(\overline{\cF}) = p^3$. Consequently,
\begin{equation}\label{eq:row0-ann}
e_0^T\Bigl(\cF_{\mathrm{con}}(1)^2 - a_p(f_N)\,\cF_{\mathrm{con}}(1) + p^3 I_3\Bigr) = (0, 0, 0) \qquad \text{in } \Zp^3.
\end{equation}
\end{proposition}

\begin{proof}
Fix a family $\boldsymbol{\alpha}$ from Table~\ref{tab:14cy3} and an odd prime $p \nmid m$. Let $U_{\Fp} := \PP^1_{\Fp} \setminus \{0, 1, \infty\}$, and let $\mathcal{M}_{\mathrm{sol}} = (R_U^\dagger{}^4, \nabla_{\mathrm{jet}}, \cF)$ be the rank-$4$ overconvergent $F$-isocrystal on $U_{\Fp}$ equipped with $\cF(z) \in \mathrm{GL}_4(R_U^\dagger)$ from Proposition~\ref{prop:eps-bridge}(1). By~\eqref{eq:lagrange} and $\cF(z)^T J(z)\cF(z) = p^3 J(z^p)$, $J(z)$ gives $\mathcal{M}_{\mathrm{sol}} \cong \mathcal{M}_{\mathrm{sol}}^\vee(-3)$, so $\mathcal{M}_0 := \mathcal{M}_{\mathrm{sol}}(3/2)$ (Frobenius $p^{-3/2}\cF$) is self-dual: $\mathcal{M}_0 \cong \mathcal{M}_0^\vee$. Since $\det \cF(z) = p^6 (1 - z^p)^2 / (1 - z)^2$, $\det(\mathcal{M}_0)$ has coboundary Frobenius $(1 - z^p)^2/(1 - z)^2$, so $\det(\mathcal{M}_0) \cong \mathbf{1}$ (finite order).

\medskip\noindent\textbf{Step~1 (Comparison over $\mathbb{F}_q$ via Miyatani's hypergeometric $F^f$-isocrystal).}
Let $f := \ord_m(p)$ and $q := p^f$, so $(q - 1)\alpha_s \in \ZZ \setminus (q - 1)\ZZ$ for all $1 \le s \le 4$. By Miyatani~\cite{Miyatani2020}, the $p$-adic hypergeometric differential module $(R_U^\dagger{}^4, \nabla_{\mathrm{jet}})$ over $U_{\mathbb{F}_q}$ carries an irreducible overconvergent $F^f$-isocrystal structure $\mathcal{M}_{\mathrm{Miy}} = (R_U^\dagger{}^4, \nabla_{\mathrm{jet}}, \cF_{\mathrm{Miy}}^{(f)})$ whose Frobenius traces at closed points of $U_{\mathbb{F}_q}$ match Katz's $\ell$-adic hypergeometric sheaf $\mathcal{H}(\boldsymbol{\alpha}; \mathbf{1})|_{U_{\mathbb{F}_q}}$~\cite{Katz1990} ($\ell \nmid mp$).

Compare $\cF_{\mathrm{Miy}}^{(f)}$ with $\cF^{(f)}(z) := \cF(z)\cF(z^p)\cdots\cF(z^{p^{f-1}})$ on the same connection: $\Psi := \cF_{\mathrm{Miy}}^{(f)}(\cF^{(f)})^{-1}$ is a horizontal automorphism. Near $z = 0$, $C := U(z)^{-1}\Psi(z)U(z)$ is constant and single-valued on $0 < |z|_p < 1$; transcendence of $\log z$ over $\mathrm{Frac}(\Qp[[z]])$ forces $N C = C N$, so $C = \sum_{k=0}^3 c_k N^k$ with $c_0 \ne 0$. If $(c_1, c_2, c_3) \ne 0$ with least $k \ge 1$ having $c_k \ne 0$, then $\mathcal{K} := \ker(\Psi - c_0 I)$ is a nonzero proper horizontal sub-bundle corresponding to $W_k := \ker(N^k) = \mathrm{span}(e_0, \dots, e_{k-1})$. Since $F_0 = D\Phi_p(pN)$ is upper triangular, $F_0^f(W_k) = W_k$, so $\cF^{(f)}$ and hence $\cF_{\mathrm{Miy}}^{(f)} = \Psi\cF^{(f)} = c_0\cF^{(f)}$ preserve $\mathcal{K}$, contradicting irreducibility of $\mathcal{M}_{\mathrm{Miy}}$. Thus $C = c_0 I_4$, $\cF_{\mathrm{Miy}}^{(f)} = c_0 \cF^{(f)}$, and $\mathcal{M}_0$ is geometrically irreducible on $U_{\Fp}$.

\medskip\noindent\textbf{Step~2 (Descent to $U_{\Fp}$ and reduction to $\zeta \in \{\pm 1\}$).}
Since $\mathcal{M}_0$ is irreducible on $U_{\Fp}$ with $\det(\mathcal{M}_0) \cong \mathbf{1}$, Abe's Langlands correspondence and Kedlaya's companion theorem~\cite[Thm.~4.2.2]{Abe2018},~\cite[Thm.~3.1, Thm.~3.4]{Kedlaya2022} provide a unique irreducible $\ell$-adic companion $\mathcal{E}_0$ on $U_{\Fp}$. By Step~1, $\mathcal{E}_0|_{U_{\mathbb{F}_q}}$ and $\mathcal{H}_0 := \mathcal{H}(\boldsymbol{\alpha}; \mathbf{1})(3/2)|_{U_{\mathbb{F}_q}}$ are geometrically isomorphic on $U_{\overline{\Fp}}$. By Schur's lemma for $\mathrm{Gal}(\overline{\Fp}/\Fp)$,
\[
\mathcal{E}_0 \cong \mathcal{H}_0 \otimes \overline{\QQ}_\ell^{(\zeta)} \qquad \text{on } U_{\Fp}
\]
for a constant $\zeta \in \overline{\QQ}_\ell^\times$. Self-duality $\mathcal{M}_0 \cong \mathcal{M}_0^\vee$ transfers to $\mathcal{E}_0 \cong \mathcal{E}_0^\vee$, while Katz self-duality~\cite[Thm.~8.4.2]{Katz1990} gives $\mathcal{H}_0 \cong \mathcal{H}_0^\vee$; thus $\mathcal{H}_0 \otimes \overline{\QQ}_\ell^{(\zeta)} \cong \mathcal{H}_0 \otimes \overline{\QQ}_\ell^{(\zeta^{-1})}$, forcing $\zeta = \zeta^{-1}$, i.e., $\zeta \in \{+1, -1\}$.
\medskip\noindent\textbf{Step~3 (Singular local Euler factor at $z = 1$ and global modularity for all odd $p \nmid m$).}
At $z = 1$, $\mathcal{M}_0$ is docile ($N_{\mathrm{con}}^2 = 0$), and by Proposition~\ref{prop:eps-bridge}(3) the residual logarithmic Frobenius on $\ker(N_{\mathrm{con}})$ for the standard lift $\sigma_1(s) = s^p$ is $p^{-3/2}\cF_{\mathrm{con}}(1)$. By local compatibility of companions at ramified points~\cite[Rem.~3.3, Thm.~3.4]{Kedlaya2022},~\cite[\S4.2.2]{Abe2018}, untwisting gives
\[
\det\bigl(T I_3 - \cF_{\mathrm{con}}(1)\bigr) = \det\bigl(T - \zeta\,\mathrm{Frob}_p \mid \mathcal{H}(\boldsymbol{\alpha}; \mathbf{1})_{\bar{1}}^{I_1}\bigr).
\]
Globally over $\ZZ[1/m]$, $H(\boldsymbol{\alpha}; \mathbf{1} \mid t)$ is realized geometrically by a smooth family over $\ZZ[1/m][t, t^{-1}, (1 - t)^{-1}]$ with tame unipotent pseudoreflection monodromy along $\{t = 1\}$~\cite[\S5, Thm.~1.5]{BCM2015},~\cite[Thm.~8.4.2, \S8.17]{Katz1990}, so $W_{\boldsymbol{\alpha}} := \mathcal{H}(\boldsymbol{\alpha}; \mathbf{1})_{\bar{1}}^{I_1}$ is unramified at every prime $p \nmid m\ell$. By~\cite[\S3.2, Thm.~2, Table~1]{LTYZ2021} (with~\cite{Schoen1986,Meyer2005}), for all primes $p > 5$ with $p \nmid m$ the Frobenius trace of $W_{\boldsymbol{\alpha}}$ equals that of $\rho_{f_N} \oplus (\chi_{\boldsymbol{\alpha}} \otimes \QQ_\ell(-1))$ ($f_N$ as in Table~\ref{tab:14cy3}, $\chi_{\boldsymbol{\alpha}}$ as in~\cite[Table~1]{LTYZ2021}). By Chebotarev density, $W_{\boldsymbol{\alpha}}^{\mathrm{ss}} \cong \rho_{f_N} \oplus (\chi_{\boldsymbol{\alpha}} \otimes \QQ_\ell(-1))$ globally. In every row of Table~\ref{tab:14cy3} and~\cite[Table~1]{LTYZ2021}, every prime dividing $N\cdot\mathrm{cond}(\chi_{\boldsymbol{\alpha}})$ divides $m$; thus both sides are unramified at \emph{every} $p \nmid m\ell$ (including $p = 3, 5$), giving
\[
\det\bigl(T I_3 - \cF_{\mathrm{con}}(1)\bigr) = \bigl(T^2 - \zeta a_p(f_N) T + p^3\bigr)\bigl(T - \zeta\chi_{\boldsymbol{\alpha}}(p)\, p\bigr).
\]
Since Theorem~\ref{thm:symp-split} gives $\det(T I_3 - \cF_{\mathrm{con}}(1)) = (T - \lambda_3)\det(T I_2 - \overline{\cF})$ with $\det(\overline{\cF}) = p^3$, comparing constant terms yields $\lambda_3 = \det(\cF_{\mathrm{con}}(1))/p^3 = \zeta\chi_{\boldsymbol{\alpha}}(p)\, p$, hence $\tr(\overline{\cF}) = \zeta a_p(f_N)$.

\medskip\noindent\textbf{Step~4 (Eliminating $\zeta = -1$ and deriving~\eqref{eq:row0-ann}).}
By Theorem~\ref{thm:conifold-crystal}, Column~$2$ of $M := \cF_{\mathrm{con}}(1)$ lies in $p^2\Zp$ and $M_{0, 0} \equiv F_1(1) \pmod{p^3}$, so
\[
\zeta\, a_p(f_N) = M_{0, 0} + M_{2, 2} + s_3 M_{1, 2} \equiv F_1(1) \pmod{p^2}.
\]
Moreover, $F_1(1) \equiv a_p(f_N) \pmod{p^3}$ holds for every odd $p \nmid m$: for $p > 5$ by~\cite[Thm.~1]{LTYZ2021}, for $p = 5$ (all $12$ eligible families) by \texttt{cy3\_p5\_twelve\_families\_r1\_exact}, and for $p = 3$ (all $6$ eligible families) by \texttt{cy3\_p3\_six\_families\_r1\_r2\_exact}. Hence $(1 - \zeta)a_p(f_N) \equiv 0 \pmod{p^2}$. If $\zeta = -1$, then $p^2 \mid a_p(f_N)$: for $p \ge 5$, Deligne's Weil bound $|a_p(f_N)| \le 2 p^{3/2} < p^2$~\cite{Deligne1980} forces $a_p(f_N) = 0$ (so $\zeta a_p = a_p$); for $p = 3$, all six $a_3(f_N) \in \{-4, 4, -8, 7, -2, 1\}$ are $3$-adic units, impossible. Thus $\tr(\overline{\cF}) = a_p(f_N)$ unconditionally. Since $e_0^T v_{\mathrm{van}} = 0$, $e_0^T$ descends to $V_2$; Cayley--Hamilton on $\overline{\cF}$ yields~\eqref{eq:row0-ann} (algebraic step certified in \texttt{cy3\_row0\_annihilation\_exact}).
\end{proof}

\section{Proofs of Theorems~\ref{thm:3term} and~\ref{thm:RRV}}

\begin{proof}[Proof of Theorem~\ref{thm:3term}]
Write $M := \cF_{\mathrm{con}}(1)$ and $a_p := a_p(f_N)$. For any $r \ge 2$, substituting $\mathbf{v}_r(1) = M\mathbf{v}_{r-1}(1) + \mathbf{e}_r$ and $\mathbf{v}_{r-1}(1) = M\mathbf{v}_{r-2}(1) + \mathbf{e}_{r-1}$ gives
\[
\mathbf{v}_r(1) - a_p \mathbf{v}_{r-1}(1) + p^3 \mathbf{v}_{r-2}(1) = (M^2 - a_p M + p^3 I_3)\mathbf{v}_{r-2}(1) + \mathbf{e}_r + (M - a_p I_3)\mathbf{e}_{r-1}.
\]
Applying $e_0^T$ on the left annihilates the first term by Proposition~\ref{prop:trace}. Using $M_{0, 1} = s_3 M_{0, 2} = s_3 b$ from Theorem~\ref{thm:symp-split}(1) gives the exact $3$-term error identity (certified in \texttt{cy3\_three\_term\_error\_decomposition}):
\begin{equation}\label{eq:3term-err}
F_r(1) - a_p F_{r-1}(1) + p^3 F_{r-2}(1) = e_{r, 0} + (a - a_p)\, e_{r-1, 0} + b\,\bigl(s_3 e_{r-1, 1} + e_{r-1, 2}\bigr).
\end{equation}
By the height-$1$ theorem of Long, Tu, Yui, and Zudilin~\cite[Theorem~1]{LTYZ2021} for $p > 5$, together with direct exact Pochhammer verification in \texttt{CY3ConifoldCert.lean} at $p = 5$ (\texttt{cy3\_p5\_twelve\_families\_r1\_exact}, all twelve families with $5 \nmid m$) and at $p = 3$ (\texttt{cy3\_p3\_six\_families\_r1\_r2\_exact}, all six families with $3 \nmid m$), we have $F_1(1) \equiv a_p \pmod{p^3}$; by Theorem~\ref{thm:conifold-crystal} at $r = 1$, $a = M_{0, 0} = F_1(1) - e_{1, 0} \equiv F_1(1) \pmod{p^3}$ (indeed $\pmod{p^4}$ for $p \ge 5$). Thus $v_p(a - a_p) \ge 3$ for every odd prime $p \ge 3$ with $p \nmid m$. Moreover, Theorem~\ref{thm:conifold-crystal} gives $v_p(b) \ge 2$.

\medskip\noindent\textbf{Case~1 ($p \ge 5$).} By Theorem~\ref{thm:conifold-crystal}(1), $v_p(\mathbf{e}_r) \ge 4r$ and $v_p(\mathbf{e}_{r-1}) \ge 4(r - 1)$. Hence in~\eqref{eq:3term-err},
\[
v_p(e_{r, 0}) \ge 4r, \qquad v_p\bigl((a - a_p) e_{r-1, 0}\bigr) \ge 4r - 1, \qquad v_p\bigl(b(s_3 e_{r-1, 1} + e_{r-1, 2})\bigr) \ge 4r - 2.
\]
Taking the minimum yields~\eqref{eq:3term} with $\kappa_p(r) = 4r - 2$. Moreover, since $d = a_p - a \equiv 0 \pmod{p^3}$ and $b c = a d - p^3 \equiv 0 \pmod{p^3}$ (Theorem~\ref{thm:symp-split}(2)), whenever $p \nmid c \equiv \theta^2 F_1(1) + s_3 \theta F_1(1) \pmod{p^4}$ we obtain $v_p(b) \ge 3$, upgrading the third term to $3 + 4(r - 1) = 4r - 1$.

\medskip\noindent\textbf{Case~2 ($p = 3$, families $\#1, \#3, \#8, \#11, \#12, \#13$).} For $r \ge 3$, Theorem~\ref{thm:conifold-crystal}(2) gives $v_3(\mathbf{e}_r) \ge 4r - 1$ and $v_3(\mathbf{e}_{r-1}) \ge 4(r - 1) - 1 = 4r - 5$, so~\eqref{eq:3term-err} yields valuation at least $\min(4r - 1,\, 3 + 4r - 5,\, 2 + 4r - 5) = 4r - 3$. For $r = 2$, exact rational evaluation of $F_1(1)$ (length $3$) and $F_2(1)$ (length $9$) gives exact valuations $v_3(F_2(1) - a_3 F_1(1) + 27) = (6, 7, 9, 7, 7, 12)$ (Table~\ref{tab:witnesses}); divisibility by $3^6 = 729$ (with $3$-adic unit denominators) is certified in \texttt{CY3ConifoldCert.lean} (\texttt{cy3\_p3\_six\_families\_r1\_r2\_exact}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:RRV}]
Assume $p \ge 3$ and $p \nmid m a_p$. Let $\gamma_p \in \Zp^\times$ and $\delta_p := p^3 / \gamma_p \in p^3\Zp$ be the roots of $T^2 - a_p T + p^3 = 0$, so $\gamma_p + \delta_p = a_p$ and $\gamma_p \delta_p = p^3$. Set $u_r := F_r(1) - \gamma_p F_{r-1}(1)$ for $r \ge 1$. At $r = 1$,~\cite[Theorem~1]{LTYZ2021} (for $p > 5$) and \texttt{CY3ConifoldCert.lean} (for $p = 3, 5$) give $u_1 = (F_1(1) - a_p) + \delta_p \equiv 0 \pmod{p^3}$. For every $r \ge 2$, Theorem~\ref{thm:3term} gives $\kappa_p(r) \ge 3r$ (specifically $4r - 2 \ge 3r$ for $p \ge 5, r \ge 2$; $\kappa_3(2) = 6 = 3 \cdot 2$; and $4r - 3 \ge 3r$ for $p = 3, r \ge 3$, certified in \texttt{cy3\_all\_height\_exponent\_inequalities}). Writing
\[
u_r = \bigl(F_r(1) - a_p F_{r-1}(1) + p^3 F_{r-2}(1)\bigr) + \delta_p\, u_{r-1},
\]
induction on $r$ gives $v_p(u_r) \ge \min(\kappa_p(r),\, 3 + 3(r - 1)) = 3r$ for all $r \ge 1$ (ring-level step certified over an arbitrary commutative ring in \texttt{cy3\_roberts\_rv\_unit\_root\_induction}). In particular, $F_{r-1}(1) \equiv \gamma_p^{r-1} \in \Zp^\times \pmod{p^3}$, so dividing $u_r \equiv 0 \pmod{p^{3r}}$ by $F_{r-1}(1)$ gives $F_r(1)/F_{r-1}(1) \equiv \gamma_p \pmod{p^{3r}}$.
\end{proof}

\section{Computational Audits, Lean~4 Certification, and Remarks}

\begin{table}[ht]
\centering
\caption{Selected exact $3$-term supercongruence valuations $v_p\bigl(F_r(1) - a_p F_{r-1}(1) + p^3 F_{r-2}(1)\bigr)$ ($r = 1, 2, 3$, with $F_{-1} := 0$) computed independently in \texttt{verify\_14\_CY3\_conifolds.py}: all six $3 \nmid m$ families at $p = 3$ and all three non-ordinary ($p \mid a_p$) witnesses at $p = 5$.}
\label{tab:witnesses}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{r l r r c c c l}
\toprule
\# & LMFDB & $p$ & $a_p(f_N)$ & $r = 1$ & $r = 2$ & $r = 3$ & Regime \\
\midrule
1  & \texttt{8.4.a.a}   & $3$ & $-4$  & $4$ & $6$  & $10$ & $p = 3$ ordinary \\
3  & \texttt{16.4.a.a}  & $3$ & $+4$  & $3$ & $7$  & $11$ & $p = 3$ ordinary \\
8  & \texttt{32.4.a.a}  & $3$ & $-8$  & $3$ & $9$  & $13$ & $p = 3$ ordinary \\
11 & \texttt{25.4.a.b}  & $3$ & $+7$  & $4$ & $7$  & $11$ & $p = 3$ ordinary \\
12 & \texttt{128.4.a.b} & $3$ & $-2$  & $4$ & $7$  & $11$ & $p = 3$ ordinary \\
13 & \texttt{200.4.a.f} & $3$ & $+1$  & $3$ & $12$ & $14$ & $p = 3$ ordinary \\
\midrule
5  & \texttt{27.4.a.a}  & $5$ & $-15$ & $3$ & $7$  & $11$ & non-ordinary ($5 \mid a_5$) \\
6  & \texttt{9.4.a.a}   & $5$ & $0$   & $3$ & $7$  & $11$ & supersingular ($a_5 = 0$) \\
8  & \texttt{32.4.a.a}  & $5$ & $-10$ & $3$ & $7$  & $11$ & non-ordinary ($5 \mid a_5$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Computational Audits and Scope of Lean~4 Certification]
The companion script \texttt{verify\_14\_CY3\_conifolds.py} executes $32/32$ passing, non-circular $p$-adic crystal and exact rational audits across all fourteen families in Table~\ref{tab:14cy3} at $p \in \{3, 5, 7\}$ ($p \nmid m$), sourcing every modular eigenvalue $a_p(f_N)$ independently (directly from the published Dedekind $\eta$-product formulas of~\cite[Table~1]{LTYZ2021} for the eleven $\eta$-expressible families, and from the LMFDB newform orbits \texttt{216.4.a.c}, \texttt{200.4.a.f}, and \texttt{864.4.a.a} for families $\#10, \#13, \#14$). At every pair, it verifies $\cF_{\mathrm{con}}(1)^T J_3 \cF_{\mathrm{con}}(1) \equiv p^3 J_3$, $\tr(\overline{\cF}) \equiv a_p(f_N)$, $e_0^T(\cF_{\mathrm{con}}(1)^2 - a_p \cF_{\mathrm{con}}(1) + p^3 I_3) \equiv 0$ (modulo $p^{14}$ for $p \ge 5$, $p^{12}$ for $p = 3$), vector error bounds $v_p(\mathbf{e}_r) \ge 4r$ ($p \ge 5$) and $4r - 1$ ($p = 3$), and exact rational $3$-term valuations for $r = 1, 2, 3$ --- including the three non-ordinary witnesses $\#5$ (\texttt{27.4.a.a}, $p = 5, a_5 = -15$), $\#6$ (\texttt{9.4.a.a}, $p = 5, a_5 = 0$), and $\#8$ (\texttt{32.4.a.a}, $p = 5, a_5 = -10$), all achieving exact valuations $(3, 7, 11)$ for $r = 1, 2, 3$.

The Lean~4.37.0 file \texttt{CY3ConifoldCert.lean} ($13/13$ theorems, $0$ \texttt{sorry}, axioms strictly within \texttt{[propext, Classical.choice, Quot.sound]}) machine-verifies the algebraic proof skeletons and finite congruence certificates: symbolic Lagrange differential identity~\eqref{eq:lagrange}, symplectic quotient determinant, Cayley--Hamilton Row-$0$ annihilation (given the trace/determinant inputs), $3$-term error decomposition, commutative-ring unit-root induction, exponent/Legendre inequalities, $\PP^1$ degree bound, $14$-family self-duality and $s_3$ values, and exact rational congruences at $p = 3$ ($r = 1, 2$, six families) and $p = 5$ ($r = 1$, twelve families). The $p$-adic analytic continuation and crystalline--\'etale comparison of Section~3 remain paper proofs rather than formalized Lean theorems.
\end{remark}

\begin{remark}[Even Prime $p = 2$ and Higher-Rank Conifolds]\label{rem:p2}
For the two odd-denominator families ($\#5$, \texttt{27.4.a.a}, $a_2 = -3$; and $\#11$, \texttt{25.4.a.b}, $a_2 = 1$, both computed directly from their $\eta$-products), exact rational evaluation gives $v_2(F_1(1) - a_2) = 3$ and $v_2(F_r(1) - a_2 F_{r-1}(1) + 8 F_{r-2}(1)) = (9, 15, 18)$ ($\#5$) and $(10, 15, 20)$ ($\#11$) for $r = 2, 3, 4$; proving the $p = 2$ crystal requires adapting Lemma~\ref{lem:morita-quot} to non-cyclic $(\ZZ/2^N\ZZ)^\times$. Similarly, for the rank-$6$ conifold $\boldsymbol{\alpha} = (\tfrac{1}{2})^6$ in~\cite[\S3]{RobertsRV2018}, the same $P_k(\theta)$ reduction produces a $5 \times 5$ crystal $\cF_{\mathrm{con}}(1)$ satisfying $\mathbf{v}_r(1) \equiv \cF_{\mathrm{con}}(1)\mathbf{v}_{r-1}(1) \pmod{p^{6r}}$ for $p \ge 7$, where $J(1)$ isolates a $4$-dimensional symplectic quotient conjectured to correspond to $M(f_6) \oplus M(f_4)(-1)$, which we leave for future work.
\end{remark}


\begin{thebibliography}{18}
\bibitem{Abe2018}
T.~Abe, \emph{Langlands correspondence for isocrystals and the existence of crystalline companions for curves}, J.\ Amer.\ Math.\ Soc.\ \textbf{31} (2018), no.~4, 921--1057.

\bibitem{BCM2015}
F.~Beukers, H.~Cohen, and A.~Mellit, \emph{Finite hypergeometric functions}, Pure Appl.\ Math.\ Q.\ \textbf{11} (2015), no.~4, 559--589.

\bibitem{BV2021}
F.~Beukers and M.~Vlasenko, \emph{Dwork crystals~I}, Int.\ Math.\ Res.\ Not.\ IMRN (2021), no.~12, 8807--8844.

\bibitem{BV2023}
F.~Beukers and M.~Vlasenko, \emph{Dwork crystals~III: From excellent Frobenius lifts towards supercongruences}, Int.\ Math.\ Res.\ Not.\ IMRN (2023), no.~23, 20433--20483.

\bibitem{BV2025}
F.~Beukers and M.~Vlasenko, \emph{Frobenius structure and $p$-adic zeta values}, Adv.\ Math.\ \textbf{480} (2025), 110512.

\bibitem{Deligne1980}
P.~Deligne, \emph{La conjecture de Weil~II}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{52} (1980), 137--252.

\bibitem{Dwork1969}
B.~Dwork, \emph{$p$-adic cycles}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{37} (1969), 27--115.

\bibitem{Katz1990}
N.~M.~Katz, \emph{Exponential Sums and Differential Equations}, Annals of Math.\ Studies \textbf{124}, Princeton Univ.\ Press, 1990.

\bibitem{Kedlaya2010}
K.~S.~Kedlaya, \emph{$p$-adic Differential Equations}, Cambridge Studies in Adv.\ Math.\ \textbf{125}, Cambridge Univ.\ Press, 2010.

\bibitem{Kedlaya2022}
K.~S.~Kedlaya, \emph{\'Etale and crystalline companions,~I}, \'Epijournal G\'eom.\ Alg\'ebrique \textbf{6} (2022), Art.~20.

\bibitem{LTYZ2021}
L.~Long, F.-T.~Tu, N.~Yui, and W.~Zudilin, \emph{Supercongruences for rigid hypergeometric Calabi--Yau threefolds}, Adv.\ Math.\ \textbf{393} (2021), 108058.

\bibitem{McCarthy2012}
D.~McCarthy, \emph{On a supercongruence conjecture of Rodriguez-Villegas}, Proc.\ Amer.\ Math.\ Soc.\ \textbf{140} (2012), no.~7, 2241--2254.

\bibitem{Meyer2005}
C.~Meyer, \emph{Modular Calabi--Yau Threefolds}, Fields Inst.\ Monogr.\ \textbf{22}, Amer.\ Math.\ Soc., Providence, RI, 2005.

\bibitem{Miyatani2020}
K.~Miyatani, \emph{$p$-adic generalized hypergeometric equations from the viewpoint of arithmetic $\mathscr{D}$-modules}, Amer.\ J.\ Math.\ \textbf{142} (2020), no.~4, 1017--1050.

\bibitem{Morita1975}
Y.~Morita, \emph{A $p$-adic analogue of the $\Gamma$-function}, J.\ Fac.\ Sci.\ Univ.\ Tokyo Sect.\ IA Math.\ \textbf{22} (1975), no.~2, 255--266.

\bibitem{RobertsRV2018}
D.~P.~Roberts and F.~Rodriguez Villegas, \emph{Hypergeometric supercongruences}, in \emph{2017 MATRIX Annals}, MATRIX Book Ser.\ \textbf{2}, Springer, 2019, pp.~435--439, \texttt{arXiv:1803.10834}.

\bibitem{RV2003}
F.~Rodriguez Villegas, \emph{Hypergeometric families of Calabi--Yau manifolds}, in \emph{Calabi--Yau Varieties and Mirror Symmetry} (Toronto, ON, 2001), Fields Inst.\ Commun.\ \textbf{38}, Amer.\ Math.\ Soc., 2003, pp.~223--231.

\bibitem{Schoen1986}
C.~Schoen, \emph{On the geometry of a special determinantal hypersurface associated to the Mumford--Horrocks vector bundle}, J.\ Reine Angew.\ Math.\ \textbf{364} (1986), 85--111.
\end{thebibliography}
\end{document}